\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\pdftrailerid{}
\hypersetup{pdftitle={A reflection boundary for estimating circle sensors from Brownian pairs},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\sinc}{\operatorname{sinc}}
\title{A reflection boundary for estimating circle sensors\\from Brownian pairs}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A scalar sensor on a circle is observed twice at a fixed positive lag on each of \(n\) independent stationary Brownian runs. For two one-parameter families of classical waveforms, we prove that estimating the sensor up to rotation and reflection has minimax expected uniform error of order \(n^{-1/4}\). The first family uses a two-harmonic Josephson waveform divided by its peak; its rate holds at each fixed positive heat time. Normalization fixes the two extreme values at \(\pm1\); the complete pair laws have a common arcsine product carrier even though the marginals vary. The second family uses the preshock Fubini wave, whose one-time amplitude distribution is unchanged by the deformation. When the dimensionless heat time is one, counting a single mixed-threshold event attains the upper rate. In the respective experiments the marked distance between sensors is comparable to \(|b-c|\), whereas total variation between the pair laws is comparable to \(|b^2-c^2|\). Inverting a bounded statistic also gives confidence sets at the reflection boundary and a root-\(n\) upper rate away from it. The lower bounds concern exact scalar pairs, not discretized observations.
\end{abstract}

\section{An observation and a target}
Consider the reading \(\cos\theta\) on a circle. A small component \(b\sin(2\theta)\) changes the shape at first order. Yet reversing the circle changes the sign of \(b\), so the distribution of the two scalar readings is identical under $b$ and $-b$. A legitimate estimation target is the shape modulo this reversal. Does access to both exact readings then resolve the size of the deformation at the usual root-\(n\) rate? This question depends on the observation law, not just on the algebraic symmetry. For example, the extrema of the unnormalized perturbed sensor move, and a rare reading beyond an old extremum can carry more information than a low-order moment suggests.

We study Brownian motion on a circle of known radius. In angle coordinates \(\T=\mathbb R/(2\pi\mathbb Z)\) its stationary law is \(\mu(\dd x)=\dd x/(2\pi)\). Write \(a=\tau/(2R^2)>0\) for the dimensionless heat time, where the physical lag \(\tau\) and radius \(R\) are fixed. The hidden pair \((X_0,X_\tau)\) has density \(K_a(x-x')\) relative to \(\mu\otimes\mu\), with
\begin{equation}\label{eq:heat}
 K_a(v)=1+2\sum_{k\ge1}e^{-ak^2}\cos(kv).
\end{equation}
This positive smooth kernel also equals \(\sqrt{\pi/a}\sum_{j\in\mathbb Z}\exp(-(v-2\pi j)^2/(4a))\) by periodization of the Gaussian. An observation under sensor \(h\) is \( (Y,Z)=(h(X_0),h(X_\tau))\), with law \(P_h\). The data are \(n\) independent such pairs. Neither hidden angle is recorded, and the two readings of a given pair need not be independent.

For continuous sensors, the marked loss is a metric on orbits under circle isometries:
\[
 d(h,g)=\inf_{\alpha\in\T,\,s=\pm1}\ \sup_{x\in\T}|h(x)-g(\alpha+sx)|.
\]
Both stationarity and the evenness of \(K_a\) are needed for these isometries to leave the observation law invariant. The stationary Brownian experiment thus depends only on the orbit of the sensor. For a given family \(h_b\) let \(P_b=P_{h_b}\) and
\[
 {\cal R}_n=\inf_{\widehat h}\sup_b\E_b\,d(\widehat h,h_b).
\]
Here the infimum is over measurable estimators with values in continuous sensor orbits. Estimators can depend on the known model and heat time. They need not take values in the family.

\begin{theorem}\label{thm:main}
In each of the following two experiments there are constants \(0<c<C<\infty\), independent of \(n\), such that \(c n^{-1/4}\le{\cal R}_n\le C n^{-1/4}\) for all sufficiently large \(n\).
\begin{enumerate}
\item For any fixed \(a>0\), put \(g_b(x)=\cos x+b\sin(2x)\) and \(h_b=g_b/\max g_b\), \(0\le b\le 1/4\).
\item At \(a=1\), put \(F_b(t)=t+b\cos t\) and define \(h_b(F_b(t))=\cos t\), \(0\le b\le 1/2\).
\end{enumerate}
Constants may depend on the family and the fixed heat time. Within each experiment \(d(h_b,h_c)\) is comparable to \(|b-c|\), and \(\TV(P_b,P_c)=\sup_A|P_b(A)-P_c(A)|\) is comparable to \(|b^2-c^2|\). On any fixed subinterval bounded away from zero the estimators constructed below have expected marked loss \(O(n^{-1/2})\).
\end{theorem}

In the first model the marginal second moment suffices for estimation. In the second, even infinitely many independent \emph{one-time} readings have identical distributions for all parameters. The change in dependence across a lag is essential. The fourth-root lower bound is a worst-case statement near zero, not a pointwise claim at zero, where the estimator that always reports $h_0$ has zero loss. Figure~\ref{fig:support} compares the two constructions. Lower bounds in both experiments must therefore be proved against the complete, real-valued pair law. Bounds derived only after measuring selected moments or binning the data do not suffice.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/support-and-arcs.pdf}
\caption{What is fixed, and what moves. \textbf{A.} For the two-harmonic sensor, dividing by the maximum fixes the upper endpoint at one; the lower endpoint follows by symmetry. This does not fix the marginal law. \textbf{B.} For the shear, the two indicated superlevel arcs shift from their positions at $b=0$ (dashed) to those at $b=1/2$ (solid). Dots are arc centers. Each length stays fixed while the center separation becomes $\sqrt{2}b$ radians ($\sqrt{2}b/\pi$ on the axis).}\label{fig:support}
\end{figure}

\paragraph{Relation to earlier results.} Both waveform families have precedents. With the phase $\phi=\pi/2-x$, the unnormalized polynomial is the two-harmonic current--phase relation of Goldobin et al.; its normalizer is their positive critical current \cite[preprint, Sec.~III.B, Eqs.~(19)--(22)]{goldobin}. The shear, after shifting both angular coordinates by $\pi/2$ and reversing the output sign, is the preshock sinusoidal Fubini wave \cite[Eqs.~(1.9)--(1.11)]{sachdev}. Webster and Blackstock \cite{webster} showed that its amplitude distribution over a full period is unchanged before shocks form. The same angular deformation, up to rotation, also occurs in the inverse Batschelet family: Jones and Pewsey's scale map at parameter $-b$ is $F_b(t)+b$, and their level-set calculation gives the two equal-height endpoints \cite[Sec.~2]{jones}.

The earlier population analysis \cite{gladden} treats exact observables and leaves finite-sample guarantees open. Gross \cite{gross} uses a Brownian trajectory to recover indicator sceneries; Dahlhaus et al. \cite{dahlhaus} study an unknown periodic pattern from a time series with a drifting hidden phase. Here the angles are unobserved and only independent pairs at a single known lag are available. For the shear, using the arcsine tail rank in both coordinates makes the four-branch density in \eqref{eq:carrier} an instance of McNeil's copula transformation \cite[Theorem~3(1)]{mcneil}. For the polynomial, the arcsine carrier is not generally its marginal.

The fourth-root mechanism is also known. Wu and Zhou \cite{wuzhou} obtain this minimax order for a symmetric Gaussian mixture with a mean identified only up to sign. See also Hallin and Ley \cite{hallin} on singular rates and Ekvall and Bottai \cite{ekvall} on inference at a boundary. Our result is the contrast within the Brownian experiment: in each specified family we bound the \emph{whole} pair law, separate shapes up to circle isometry, and match the lower bound with a statistic. A marginal moment suffices for the polynomial; the shear needs the dependence between the readings.

\section{From the pair density to a statistical bound}\label{sec:mechanism}
Let \(\nu(\dd y)=\dd y/(\pi\sqrt{1-y^2})\) on \((-1,1)\). A way to treat two moving branches at a scalar extremum is to parametrize the sensor by an increasing circle coordinate \(F_b\) with \(h_b(F_b(t))=\cos t\). Then, writing \(r=\arccos y,\ t=\arccos z\), the density of \((Y,Z)\) relative to \(\nu\otimes\nu\) is
\begin{equation}\label{eq:carrier}
 f_b(y,z)=\tfrac14\sum_{\sigma,\rho=\pm1}
 F'_b(\sigma r)F'_b(\rho t)
 K_a(F_b(\sigma r)-F_b(\rho t)).
\end{equation}
Indeed, change each angle to its \(F_b\)-coordinate in the hidden pair density, then sum the two inverse branches of cosine in each variable. Their scalar Jacobians have been included in \(\nu\); the endpoints have zero probability. The reference measure is common to all \(b\) but need not be their common marginal.

Suppose in a symmetric signed extension of the parameter range that \(f_b=f_{-b}\), \(f_b\ge\lambda>0\), and \(\sup|\partial_b^2 f_b|\le M\). Since \(\partial_b f_0=0\), integrating the second derivative gives \(|\partial_b f_b|\le M|b|\). Integrating this bound between \(b,c\ge0\) yields
\begin{equation}\label{eq:chi}
 |f_b-f_c|\le\tfrac M2 |b^2-c^2|,\qquad
 \chi^2(P_b\Vert P_c)
 =\int (f_b-f_c)^2/f_c\dd(\nu\otimes\nu)
 \le L(b^2-c^2)^2 ,
 \quad L=M^2/(4\lambda).
\end{equation}
Pointwise smoothness in \(b\) only away from extrema is not enough here. We verify uniformity separately in each family.

\begin{lemma}\label{lem:test}
Suppose \eqref{eq:chi} holds on \([0,B]\), and \(k|b-c|\le d(h_b,h_c)\le K|b-c|\). Assume there exists a measurable statistic \(T(Y,Z)\in[0,1]\) for which \(m(b)=\E_bT\) is continuous and strictly monotone on \([0,B]\), with \(|m(b)-m(c)|\ge\gamma |b^2-c^2|\) for some \(\gamma>0\). Then the rate, local upper bound, and total variation comparisons in Theorem~\ref{thm:main} hold.
\end{lemma}
\begin{proof}
At sample size \(n\) compare \(0\) and \(v=\min(B,(\log 2/(Ln))^{1/4})\), taking any positive admissible \(L\). Independence gives \(1+\chi^2(P_v^n\Vert P_0^n)=(1+\chi^2(P_v\Vert P_0))^n\le\exp(nLv^4)\le2\). Cauchy--Schwarz bounds their total variation by \(1/2\). For any estimate, select the nearer of the two orbits. On a wrong decision its loss is at least \(d(h_v,h_0)/2\) by the triangle inequality. Equal-prior testing error is at least \((1-\TV(P_v^n,P_0^n))/2\), so the maximum risk is at least \(kv/8\).

Let \(\bar T\) be the average of the \(n\) statistics. Clip it to \(m([0,B])\) before inversion to obtain \(\hat b\). Clipping cannot increase distance to \(m(b)\). Thus
\[
 |\hat b^2-b^2|\le \gamma^{-1}|\bar T-m(b)|,\quad
 d(h_{\hat b},h_b)\le K\sqrt{|\bar T-m(b)|/\gamma}.
\]
Since \(\E|\bar T-m(b)|\le 1/(2\sqrt n)\), Jensen's inequality gives the uniform risk bound \(K(2\gamma)^{-1/2}n^{-1/4}\). For \(b\ge b_*>0\), instead divide the squared-parameter error by \(\hat b+b\ge b_*\). Finally \(\TV(P_b,P_c)\ge |\E_b T-\E_c T|\) by the layer-cake formula, while \(\TV(P_b,P_c)\le\sqrt{\chi^2(P_b\Vert P_c)}/2\).
\end{proof}

\section{A degree-two family on a fixed scalar support}\label{sec:poly}
For \(|b|\le1/4\), the range of \(g_b=\cos x+b\sin(2x)\) is symmetric since \(g_b(\pi-x)=-g_b(x)\). Define
\[
 s=\frac{4b}{1+\sqrt{1+32b^2}},\qquad c_b=\arcsin s,\qquad
 H_b=\sqrt{1-s^2}(1+2bs).
\]
The critical point equation is \(2b(1-2s^2)=s\). Its small root is the displayed \(s\), with \(s^2\le9/64\) since \(s\) increases with \(b\ge0\) and \(s(1/4)=(\sqrt3-1)/2<3/8\). The derivative
\[
 g_b'(x)=-(\sin x-s)\{1+4b(\sin x+s)\}
\]
has no other zeros than \(c_b,\pi-c_b\). The second factor is at least \(1-4|b|+4bs>0\), including at \(|b|=1/4\). Both critical points are uniformly nondegenerate by compactness. The maximum is \(H_b=g_b(c_b)\) and \(1\le H_b\le 5/4\) by evaluation at \(0\) and the triangle inequality. Thus \(h_b=g_b/H_b\) has exactly the two fixed critical values \(\pm1\). Reflection gives \(h_{-b}(-x)=h_b(x)\).

\paragraph{Regularizing the inverse branches.}
There is a unique increasing degree-one lift \(F_b\) such that \(h_b(F_b(t))=\cos t\), \(F_b(0)=c_b\), and \(F_b(\pi)=\pi-c_b\). Invert on each monotone physical arc corresponding to an open half-circle of the coordinate \(t\). At the maximum write
\[
 1-h_b(c_b+x)=x^2 A(b,x),\qquad
 A(b,0)=-h_b''(c_b)/2>0 .
\]
Division of the real-analytic Taylor series by \(x^2\) gives a jointly real-analytic \(A\). For \(t\) near zero solve \(x\sqrt{A(b,x)}=\sqrt2\sin(t/2)\). The derivative in \(x\) at zero is positive, so this signed equation extends the two branches analytically through their common endpoint, with positive derivative in \(t\). At the minimum use \(1+h_b(\pi-c_b+x)=x^2 A_-(b,x)\) and right side \(\sqrt2\sin((t-\pi)/2)\). On the rest of the circle ordinary implicit differentiation suffices. The local maps agree by monotonicity. Compactness in \(b,t\) bounds the necessary derivatives and bounds \(F_b'\) away from zero. This argument works in a neighborhood of the parameter endpoints since nondegeneracy is strict there.

Formula~\eqref{eq:carrier} now has a strictly positive lower bound for fixed \(a>0\), as \(K_a\) is positive on the compact circle. Its second parameter derivative is uniformly bounded as a function of \(b,r,t\). Reflection of the hidden angles identifies \(P_b=P_{-b}\), hence the densities coincide everywhere in these angular coordinates by continuity. This proves~\eqref{eq:chi}. Normalization did more than make a moment easy to compute: it removed the moving support from a comparison between \emph{complete} pair laws.

\paragraph{Separation of shapes.}
Under every rotation or reflection the Euclidean length of the real coefficient vector of the second harmonic is invariant. For \(b\ge0\) this length is \(b/H_b\). Differentiating the maximum gives \(H'_b=\sin(2c_b)\) (the spatial derivative at the maximum vanishes), hence
\[
 (b/H_b)'=\cos(c_b)/H_b^2\ge 1/2
\]
using the bounds above. By Parseval, the uniform norm dominates the \(L^2(\mu)\) norm, which dominates the difference between the harmonic lengths divided by \(\sqrt2\). On the other hand, \(|\partial_b h_b|\le2\) follows from \(H_b\ge1\), \(|H'_b|\le1\), and \(|g_b|\le H_b\). We obtain
\begin{equation}\label{eq:dpoly}
 \frac{|b-c|}{2\sqrt2}\le d(h_b,h_c)\le 2|b-c|.
\end{equation}

\paragraph{A statistic for the square.}
Use \(T=(Y^2+Z^2)/2\). Orthogonality gives \(m(b)=(1+b^2)/(2H_b^2)\). Put \(u=s^2,\ w=b^2\). Eliminating \(b\) by the critical point equation yields
\[
 w=\frac{u}{4(1-2u)^2},\quad H_b^2=\frac{(1-u)^3}{(1-2u)^2},\quad
 m=\frac{4-15u+16u^2}{8(1-u)^3}.
\]
The derivative \(dw/du\) is positive throughout, including at \(u=0\), and division of the two derivatives gives
\[
 -\frac{\dd m}{\dd w}=
 \frac{(3-2u-16u^2)(1-2u)^3}{2(1-u)^4(1+2u)}>\tfrac13 .
\]
Indeed, the two numerator factors take their minima on \([0,9/64]\) at \(9/64\). In the denominator bound \((1-u)^4\) by one and \(1+2u\) by \(1+18/64\). The resulting rational lower bound is \(182505/524288>1/3\). Lemma~\ref{lem:test} proves part 1 of Theorem~\ref{thm:main}. Although \(b=0\) is a sensor of degree one, even the punctured family of exact degree two has the same worst-case lower order: compare \(b\) and \(2b\) with \(b\) a sufficiently small multiple of \(n^{-1/4}\), since their squared parameters differ by \(3b^2\).

\section{Identical one-time laws}\label{sec:shear}
The mean inversion in the preceding section requires a varying marginal second moment. In the family below, \(\E_b[(Y^2+Z^2)/2]=1/2\) for all \(b\); it is the mean, not necessarily the distribution of this paired statistic, that stays fixed. To realize this case put \(F_b(t)=t+b\cos t\) for \(|b|\le1/2\). Its derivative is at least \(1/2\), so the induced sensor \(h_b=\cos\circ F_b^{-1}\) is real analytic. It need not be a trigonometric polynomial. The two Jacobians \(1-b\sin r,1+b\sin r\) add to two for each reading. Thus the marginal is exactly \(\nu\). The superlevel arc for reading \(y\) has endpoints \(F_b(\pm r)=by\pm r\), halfwidth \(r=\arccos y\), and center \(by\). If only the first reading of each independent run is retained, its entire sample law is $\nu^{\otimes n}$ for every $b$. This is a statement about one-time sampling, not about pooling two dependent readings from the same run.

\paragraph{The complete law.} In \eqref{eq:carrier} set \(U=\sin r,V=\sin t\). The summands become
\begin{equation}\label{eq:shear}
 (1-b\sigma U)(1-b\rho V)\,
 K_a(\sigma r-\rho t+b(y-z)).
\end{equation}
The density is even in \(b\) by changing both signs and using the evenness of \(K_a\). All four weights are positive and sum to four. Define \(A_j=2\sum_{k\ge1} k^j e^{-ak^2}\), \(j=0,1,2\), and
\[
 \lambda_a=\max\{1-A_0,\sqrt{\pi/a}e^{-\pi^2/(4a)}\},\qquad
 D_a=A_0+6A_1+\tfrac92 A_2.
\]
The Fourier series and the nearest Gaussian term in the periodic representation each give the stated lower bound for \(K_a\), so \(f_b\ge\lambda_a>0\). A weight and its first two derivatives have absolute values at most \(9/4,3,2\), respectively. In the sum of weight second derivatives the constant part of \(K_a\) cancels. Since \(|y-z|\le2\), the product rule in~\eqref{eq:shear} gives \(|\partial_b^2 f_b|\le 2A_0+12A_1+9A_2=2D_a\). Therefore \eqref{eq:chi} holds with \(L=D_a^2/\lambda_a\) for every \(a>0\). This density bound does not require a numerical quadrature.

\paragraph{Marked distance.} Because \(F_b(\pi-t)=\pi-F_b(t)\), one has \(h_b(\pi-x)=-h_b(x)\). Hence the second cosine coefficient vanishes. The sine coefficient, with the real Fourier convention, is
\begin{align}
 B_2(b)&=2\int_\T h_b(x)\sin(2x)\,\mu(\dd x)\\
 &=2\int_\T\sin^2 t\cos t\sin(2b\cos t)\,\mu(\dd t).\label{eq:sine}
\end{align}
Indeed, substitute \(x=F_b(t)\), write \(2\sin(2F_b)F'_b=-\partial_t\cos(2F_b)\), and integrate by parts. The term proportional to \(\sin t\cos(2t)\cos(2b\cos t)\) integrates to zero by oddness. Differentiating \eqref{eq:sine}, using \(\cos(2b\cos t)\ge\cos(1)\ge1/2\) and \(\int\sin^2t\cos^2t\dd\mu=1/8\), gives \(B_2'(b)\ge1/4\). Thus its nonnegative magnitude separates \(b,c\ge0\). Differentiating the inverse coordinate at fixed \(x\) gives \(|\partial_b F_b^{-1}(x)|\le2\). The same argument as in~\eqref{eq:dpoly} proves
\begin{equation}
 |b-c|/(4\sqrt2)\le d(h_b,h_c)\le2|b-c|.
\end{equation}

\paragraph{A pair event detects the shear.}
Set \(y=1/\sqrt2,\ z=-1/\sqrt2\). Use \(T=\mathbf1_{\{Y>y,\ Z>z\}}\); its mean \(q\) depends on \(b\) through the distance \(\delta=\sqrt2 b\) between the centers of arcs of halfwidths \(\pi/4,3\pi/4\). Integrating \eqref{eq:heat} over both arcs at \(a=1\) gives
\begin{equation}\label{eq:cap}
 q(b)=3/16+\frac{2}{\pi^2}\sum_{k\ge1}e^{-k^2}
     \frac{\sin(k\pi/4)\sin(3k\pi/4)}{k^2}\cos(k\delta).
\end{equation}
To obtain a lower bound on the change in \(q\), put \(x=\cos\delta\) and use \(\cos(k\delta)=T_k(x)\). The Chebyshev derivative satisfies \(|T_k'|\le k^2\) on \([-1,1]\) by \(|\sin(k\delta)|\le k|\sin\delta|\) and continuity. In the derivative of \eqref{eq:cap} with respect to \(x\), the \(k=1\) term is \(e^{-1}/\pi^2\). Relative to that term, the absolute sum of all others is bounded by
\[
 \sum_{k\ge2} k^2 e^{-(k^2-1)}<\tfrac14.
\]
Here we used \(|\sin(k\alpha)|\le k\sin\alpha\) for \(\alpha=\pi/4,3\pi/4\). For the numerical-free tail bound, the first term is \(4e^{-3}<1/5\), using \(e^3>20\); the ratio of consecutive terms is at most \((3/2)^2 e^{-5}<1/50\) for \(k\ge2\), since \(e^5> 225/2\). Thus \(\partial q/\partial x\ge 3e^{-1}/(4\pi^2)\). Since \(-\dd x/\dd(b^2)=\sinc(\sqrt2 b)\ge1-(\sqrt2 b)^2/6\ge 11/12\) (here $\sinc t=\sin(t)/t$, continued at zero),
\begin{equation}\label{eq:event}
  -\dd q/\dd(b^2)\ge 11e^{-1}/(16\pi^2).
\end{equation}
This verifies the final hypothesis of Lemma~\ref{lem:test}, proving part 2. The upper rate here uses a pair statistic, even though the lower rate allows the full pair. We have not used finite Fourier degree for this family. We claim the matched rate here at \(a=1\), not an upper bound uniform over all lags.

Figure~\ref{fig:slopes} shows why inversion remains stable in the squared coordinate even at $b=0$.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/detecting-the-square.pdf}
\caption{Two statistics detect the squared deformation $w=b^2$. \textbf{A.} Negative slope of the marginal second moment in the polynomial family. \textbf{B.} Negative slope of the pair-event probability at $a=1$, evaluated from~\eqref{eq:cap} with Fourier terms $k=1,\ldots,8$. Dashed lines show the respective rigorous lower bounds $1/3$ and $11e^{-1}/(16\pi^2)$; the different vertical scales do not compare the efficiencies of the two estimators.}\label{fig:slopes}
\end{figure}

\section{Confidence at the boundary and diagnostic checks}
Either monotone statistic also leads to a finite-sample interval valid at \(b=0\). If \(\alpha\in(0,1)\) and \(e_n=\sqrt{\log(2/\alpha)/(2n)}\), define
\[
  {\cal C}=\{c\in[0,B]: |m(c)-\bar T|\le e_n\}.
\]
It is a (possibly empty) interval, since \(m\) is monotone. Hoeffding's inequality \cite{hoeffding} applied to the \(n\) independent bounded variables gives \(\Pr_b(b\in{\cal C})\ge1-\alpha\). If \(c,c'\) both belong, \(|c^2-c'^2|\le2e_n/\gamma\) so the corresponding marked diameter is at most \(K(2e_n/\gamma)^{1/2}\). The same coverage guarantee applies at $b=0$: the proof never divides by $b$. It applies to exact inversion, not a floating-point approximation; a pair, not each of its coordinates, is the sampling unit.

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/complete-pair-diagnostic.pdf}
\caption{Complete pair-law divergence at heat time $a=1$, divided by $b^4$. Circles show midpoint quadrature with 72 cells per angle; crosses show an independent implementation with 112 cells per angle. They coincide at the plotted resolution. The horizontal ticks are successive doublings of $b$; the vertical scale is linear and differs by panel. Only the eight tested values are shown. These are numerical diagnostics, not limiting constants or lower-bound proofs.}\label{fig:checks}
\end{figure}

\par\noindent\begin{minipage}{\linewidth}
As a scale check, at \(a=1\) the heat series for the shear give \(D_1\simeq9.612\) and \(D_1^2/\lambda_1\simeq406.32\). These are conservative bounds, not proposed limiting constants. In a midpoint integration on \(72\times72\) equal angular cells, the shear gives \(\chi^2(P_b\Vert P_0)/b^4\simeq 0.2362\) at \(b=1/2\) and \(0.2503\) at \(b=1/16\). Figure~\ref{fig:checks} shows these values alongside the other tested parameters. The same diagnostic on the normalized polynomial family is about \(24.06\) at \(b=1/4\). The carrier removes the scalar endpoint singularities from these integrations. These numbers check the observation formula in two distinct models; neither numerical constancy nor a finite mesh proves a uniform density bound.
\end{minipage}\par

\paragraph{What the obstruction does and does not imply.}
Any larger class containing one of the two families inherits its lower bound for the same data and loss. No matching upper bound for unrestricted sensors follows from a parametric inversion. Binning or adding parameter-independent measurement noise to these same observations cannot remove the lower bound: a common observation channel contracts the total variation distance used in Lemma~\ref{lem:test}. This does not give a matching upper bound for noisy data. An entire trajectory, selectable lags, externally tagged positions, or an unknown clock are different experiments. An unnormalized degree-two perturbation illustrates the issue: probabilities in fixed bins with regular endpoints can vary quadratically under reflection symmetry, yet its changing extrema change the support of its full law. Data processing runs from the raw readings to bins, not in reverse. The common-support proof and the identical-marginal example locate the obstruction in the experiment itself, rather than in information lost by selecting a statistic.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}
\bibitem{gladden} M. Gladden, \emph{Recovering marked circles and spheres from scalar Brownian observations: finite-moment certificates and one-lag rigidity}, 2026, v0.4, \href{https://hexagonmath.org/2612.08188v1}{Hexagon Math 2612.08188v1}.
\bibitem{gross} R. Gross, \emph{Brownian motion can feel the shape of a drum}, Stochastic Processes and their Applications \textbf{167} (2024), 104233. \href{https://arxiv.org/abs/2011.14153}{arXiv:2011.14153}.
\bibitem{hallin} M. Hallin and C. Ley, \emph{Skew-symmetric distributions and Fisher information: The double sin of the skew-normal}, Bernoulli \textbf{20} (2014), 1432--1453. \href{https://arxiv.org/abs/1209.4177}{arXiv:1209.4177}.
\bibitem{ekvall} K. O. Ekvall and M. Bottai, \emph{Confidence regions near singular information and boundary points with applications to mixed models}, Annals of Statistics \textbf{50} (2022), 1806--1832. \href{https://arxiv.org/abs/2103.10236}{arXiv:2103.10236}.
\bibitem{hoeffding} W. Hoeffding, \emph{Probability inequalities for sums of bounded random variables}, J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30. \href{https://doi.org/10.1080/01621459.1963.10500830}{doi:10.1080/01621459.1963.10500830}.
\bibitem{goldobin} E. Goldobin, D. Koelle, R. Kleiner, and A. Buzdin, \emph{Josephson junctions with second harmonic in the current-phase relation: Properties of $\varphi$ junctions}, Phys. Rev. B \textbf{76} (2007), 224523. \href{https://doi.org/10.1103/PhysRevB.76.224523}{doi:10.1103/PhysRevB.76.224523}; \href{https://arxiv.org/pdf/0708.2624\#page=4}{preprint}.
\bibitem{sachdev} P. L. Sachdev and K. R. C. Nair, \emph{Evolution and decay of cylindrical and spherical nonlinear acoustic waves generated by a sinusoidal source}, J. Fluid Mech. \textbf{204} (1989), 389--404. \href{https://doi.org/10.1017/S0022112089001795}{doi:10.1017/S0022112089001795}.
\bibitem{webster} D. A. Webster and D. T. Blackstock, \emph{Amplitude density of a finite amplitude wave}, J. Acoust. Soc. Am. \textbf{65} (1979), 1053--1054. \href{https://doi.org/10.1121/1.382574}{doi:10.1121/1.382574}.
\bibitem{jones} M. C. Jones and A. Pewsey, \emph{Inverse Batschelet distributions for circular data}, Biometrics \textbf{68} (2012), 183--193. \href{https://doi.org/10.1111/j.1541-0420.2011.01651.x}{doi:10.1111/j.1541-0420.2011.01651.x}.
\bibitem{dahlhaus} R. Dahlhaus, T. Dumont, S. Le Corff, and J. C. Neddermeyer, \emph{Statistical inference for oscillation processes}, \href{https://arxiv.org/abs/1412.4912v3}{arXiv:1412.4912v3} (2016).
\bibitem{mcneil} A. J. McNeil, \emph{Modelling volatile time series with V-transforms and copulas}, Risks \textbf{9} (2021), 14. \href{https://doi.org/10.3390/risks9010014}{doi:10.3390/risks9010014}.
\bibitem{wuzhou} Y. Wu and H. H. Zhou, \emph{Randomly initialized EM algorithm for two-component Gaussian mixture achieves near optimality in $O(\sqrt n)$ iterations}, Math. Stat. Learn. \textbf{4} (2021), 143--220. \href{https://doi.org/10.4171/MSL/29}{doi:10.4171/MSL/29}; see \href{https://arxiv.org/pdf/1908.10935\#page=51}{preprint, Appendix~B, Theorem~10}.
\end{thebibliography}
\end{document}